\documentclass[11pt,a4paper]{article}
\usepackage[margin=22mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,array,microtype,xcolor,hyperref}
\hypersetup{pdftitle={The Ninth and Tenth Returns of Langton's Ant on Hyperbolic Square Tilings},pdfauthor={T. daesaka},colorlinks=true,linkcolor=blue!50!black,urlcolor=blue!50!black,citecolor=blue!50!black}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\newcommand{\Z}{\mathbb Z}
\newcommand{\eps}{\varepsilon}

\newcommand{\RAC}{\mathcal W_q}
\newcommand{\word}[1]{\mathtt{#1}}

\title{The Ninth and Tenth Returns of Langton's Ant on Hyperbolic Square Tilings\\[3pt]\large A computer-assisted proof by hierarchical predecessor certificates}
\author{T. daesaka}
\date{}
\begin{document}
\maketitle
\begin{abstract}
We prove the seventh through tenth positive return times of the two-colour Langton ant started on an all-white regular hyperbolic square tiling $\{4,q\}$, simultaneously for every integer $q\ge6$. The ninth is a degree-nine polynomial in $q$ with leading coefficient $2$, and the tenth follows exactly $q$ updates later. We also recover the first six returns without using any earlier return theorem. The proof is computer-assisted: an explicit fixed-depth binary grammar yields affine-indexed occurrences, and a piecewise affine predecessor certificate specifies the preceding read of each visited square. We verify the certificate over all valences by integer arithmetic and prove separation of the first-visit domains by a common-ancestor induction in a right-angled Coxeter group. A finite modular search, with a proved bound and a stable large-valence tail, excludes all root collisions. This converts an empirical motion-word hierarchy into a theorem for an infinite family of tilings. An additional degree-nine polynomial counts distinct squares read before the tenth return. The complete grammar, certificate, verifier sources and computation records are provided in the public reproducibility repository. The result establishes a finite prefix. Highway formation, arbitrary hierarchy depth and infinite recurrence remain outside its scope.
\end{abstract}
\noindent\textbf{Keywords:} Langton ant; hyperbolic tilings; return times; computer-assisted proof; Coxeter groups; symbolic dynamics

\section{Introduction}
In the all-white initial condition, Langton's ant has a deterministic binary read sequence, yet even the initial transient can be difficult to describe. Gajardo's symbolic projection treats ant dynamics on biregular graphs and relates admissible colour words to graph geometry \cite{gajardo}; the computational complexity of the planar ant has also been studied \cite{complexity}. These results motivate a more specific question: how do the exact initial returns depend on the valence of the regular square tiling?

The return-time candidates and motion-word hierarchy were introduced in the companion preprint \cite{companion}. The present approach consists in first compressing the sequence into nested repetitions and then proving its legality and origin visits separately. The grammar is specified in Appendix~\ref{app:grammar}; the first six returns are included so that the result is independent of any companion manuscript. The main contribution is the explicit all-valence certification of a long all-white trajectory, using predecessor maps and hierarchical separation of first-visit domains.

\paragraph{Conventions.}
The tiling is the infinite simply connected regular tiling $\{4,q\}$ of the hyperbolic plane. The ant enters a square through one side, reads its bit, leaves by the next clockwise side for bit $0$ and by the previous side for bit $1$, flipping the read bit before crossing. Initially all bits are $0$. Time $t$ means the position after $t$ updates, before reading the next bit (the initial read is at $t=0$). We count returns to the initial square irrespective of orientation, excluding $t=0$. Rotating the initial entering side changes only the global reference frame.

\begin{theorem}[Return times]\label{thm:main}
For each integer $q\ge6$, the first ten positive return times $R_i(q)$ of the all-white ant are
\begin{align*}
R_1&=q, & R_2&=2q, & R_3&=q^2,\\
R_4&=q^3-3q, & R_5&=q(q^2+q-5), & R_6&=2q(q^2-4),
\end{align*}
and
\begin{align}
R_7={}&q^9-13q^8+58q^7-70q^6-207q^5\notag\\
      &+670q^4-500q^3-87q^2+41q,\label{eq:r7}\\
R_8={}&R_7+q,\notag\\
R_9={}&2q^9-26q^8+116q^7-142q^6-399q^5\notag\\
      &+1321q^4-1072q^3-30q^2+77q,\label{eq:r9}\\
R_{10}={}&R_9+q.\notag
\end{align}
There are no other returns at times $0<t\le R_{10}$. 
\end{theorem}

\begin{table}[h]
\centering
\caption{Selected evaluations of the exact return polynomials. These values are consequences of the theorem, not the range of the proof.}
\label{tab:values}
\begin{tabular}{r r r r r}
\toprule
$q$ & $R_7$ & $R_8$ & $R_9$ & $R_{10}$\\
\midrule
6 & 360,858 & 360,864 & 710,022 & 710,028\\
7 & 2,895,403 & 2,895,410 & 5,744,319 & 5,744,326\\
8 & 15,098,760 & 15,098,768 & 30,059,240 & 30,059,248\\
9 & 59,825,997 & 59,826,006 & 119,309,319 & 119,309,328\\
\bottomrule
\end{tabular}
\end{table}

\section{The faithful position model}
Let $r$ be the clockwise quarter-turn about the initial square centre, and $h$ the half-turn about the midpoint of the entering side. By choosing the reference frame convention consistently, one step updates the frame on the right by
\[
a=rh\quad(0), \qquad b=r^{-1}h\quad(1),\qquad c=ab^{-1}=r^2.
\]
The oriented triangle consisting of that side and the two segments joining its endpoints to the square centre has angles $\pi/q,\pi/q,\pi/2$. The rotations $a,b$ are rotations about the two adjacent vertices of order $q$ (with inverse senses in the triangle presentation), and $ab^{-1}$ is the centre half-turn. The reflection triangle tessellation gives the faithful orientation-preserving triangle group
\begin{equation}\label{eq:triangle}
H=\langle a,b\mid a^q=b^q=(ab^{-1})^2=1\rangle.
\end{equation}
Indeed this triangle is a Coxeter fundamental domain; the presentation is that of the even subgroup of its reflection group \cite[Ch.~3--6]{davis}. Both generators preserve the bipartite classes of the square vertices. The face stabilizer in $H$ is exactly $\{1,c\}$: an orientation-preserving symmetry fixing the square is a power of $r$, and only the even powers preserve the vertex classes. Thus the cell of frame $g$ is the left coset $g\langle c\rangle$. In particular equal cells need not have equal orientations.

We use a short symbolic form of \eqref{eq:triangle}. The involution exchanging $a$ and $b$ defines an automorphism of $H$. Adjoin its implementing involution $s_0$. Eliminate $b=s_0as_0$ and set $s_i=a^is_0a^{-i}$, $i\in\Z/q\Z$. The resulting presentation is
\[
H\rtimes C_2\cong \RAC\rtimes C_q,\qquad
\RAC=\langle s_i\mid s_i^2=1,\ [s_i,s_{i+1}]=1\rangle,
\]
where $C_q$ acts by cyclically shifting the subscripts. To see the isomorphism, the relators $s_0^2=1$, $a^q=1$, $(as_0a^{-1}s_0)^2=1$ imply all displayed relations, and conversely those relations reconstruct the presentation after eliminating $s_i$ for $i\ne0$. We have
\[
a^j=(\eps,j),\qquad b^j=(s_0s_j,j),\qquad c=(s_1s_0,0).
\]
Here a pair $(L,k)$ records a reflection word and a shift. Multiplication concatenates the first word with the second word shifted by $k$, and adds shifts modulo $q$. In particular $g$ and $g'$ represent the same cell if and only if their relative pair $(L,k)=g^{-1}g'$ satisfies
\begin{equation}\label{eq:cell}
 k=0 \pmod q,\quad L=1\ \text{or}\ L=s_0s_1\quad\text{in }\RAC .
\end{equation}
We use the standard right-angled Coxeter normal form: a word is reduced exactly when no two identical generators can be brought together by exchanges of adjacent commuting generators; reduced expressions for the same element differ only by those exchanges \cite[Sec.~3.4]{davis}. This also gives a deterministic reducer: append one letter to a reduced word, scanning from the right past commuting letters; cancel an identical letter if encountered, otherwise append. The resulting word remains reduced. For any fixed bounded word length, all these tests can be encoded as finite Boolean combinations of congruences of labels.

\section{A finite hierarchy of occurrences}
\label{sec:grammar}
A motion word is a binary sequence considered formally before checking its legality: each $0$ contributes $a$, and each $1$ contributes $b$. Its length counts updates. We use concatenation and powers $U^{q+B}$ for fixed integer $B\le0$, as specified in Appendix~\ref{app:grammar}. The four prefixes $P_7,P_8,P_9,P_{10}$ have lengths \eqref{eq:r7}--\eqref{eq:r9} and the stated $q$ offsets. Their endpoint frames in $H$ are respectively $1,1,c,c$. Length and endpoint identities follow by recursion over the given grammar, using $a=cb$, $a^q=b^q=c^2=1$. In particular, every one of the eleven distinct bodies of a variable repetition in $P_{10}$ has endpoint conjugate to $a^{\pm1}$ or $b^{\pm1}$. A repetition of count zero is empty. The identities are verified by the supplied symbolic generator and can also be checked directly from the appendix.

Unfold the syntax tree of $P_{10}$ by retaining one child for each variable repetition, but retaining all concatenation children, including expansions of constant powers. Number its bit leaves by zero-based depth-first order. An occurrence consists of a leaf type $i$ and an index vector $x=(x_1,\ldots,x_d)$ at the repetition nodes on its path, with
\begin{equation}\label{eq:domain}
0\le x_j<q+B_{ij}.
\end{equation}
Each leaf fixes its bit $w_i$. The occurrence time is a sum of lengths of preceding concatenation children and terms $x_j |U_j|$. Lexicographic comparison of the complete paths with repetition indices inserted is precisely temporal order, even though times themselves involve polynomials in $q$. Empty index boxes contribute no occurrences. This defines each time $0\le t<|P_{10}|$ uniquely.

For a prefix frame before a leaf, take the ordered products of the fixed preceding concatenation children and the endpoints of the $x_j$ preceding copies. A fixed word has bounded length in the generators after symbolic evaluation; a variable repeat endpoint $v a^{\pm x_j}v^{-1}$ or $v b^{\pm x_j}v^{-1}$ has a bounded-length representation via the identities above. Consequently every occurrence frame has the form $(L,k)$ where each letter's subscript and $k$ are affine integer functions of the indices, read modulo $q$. This property, not the expanded word length, controls the following certification.

\section{Predecessors certify legality}
\begin{lemma}[Predecessor criterion]\label{lem:chain}
For a finite formal word, let $X(t)$ be its pre-update cell and $w(t)$ its bit. Suppose a function $F$ assigns each occurrence either a predecessor $F(t)$ or the symbol $\bot$, satisfying:
\begin{enumerate}
\item $F(t)=\bot$ implies $w(t)=0$;
\item otherwise $F(t)<t$, $X(F(t))=X(t)$, and $w(F(t))=1-w(t)$;
\item $F$ is injective on its non-root domain;
\item the cells $X(t)$ for $F(t)=\bot$ are pairwise distinct.
\end{enumerate}
Then the formal word is legal from the all-white state, and $F(t)$ is exactly the preceding read of its cell when such a read exists.
\end{lemma}
\begin{proof}
Repeated application of $F$ terminates by strict temporal descent. Each component has a root, is a chain by injectivity, and lies in a single cell. Distinct roots lie in distinct cells and hence every cell's reads comprise exactly one chain. The first bit of that chain is white and subsequent bits alternate. This is precisely the turn-and-flip rule, so induction over time establishes legality.
\end{proof}

The certificate assigns to each of the 3,517 leaf types a finite family of branches. A branch domain is a conjunction of affine integer inequalities in $(q,x)$; a non-root branch specifies a predecessor leaf and an affine map for its repetition indices. The data are provided as \texttt{J5/prev\_rules\_final\_3517.json}; they are mathematical witness data, not inferred claims taken on trust. The coefficient convention is $(q,x_1,\ldots,x_d,1)$, and a branch test with a false flag negates the weak inequality. A target leaf of $-1$ denotes a root. The certificate was constructed by fitting exact finite trajectories and correcting some ambiguous formulas through targeted verification; no statistical inference is used in the proof.

For each leaf type, the checker negates coverage and checks all pairs of branches for overlap. For a non-root branch it also asks whether a target index lies outside its box, whether its target path fails to precede the source, or whether its position differs. The bits are directly compared. It checks injectivity by considering every unordered pair of non-root branches with the same target leaf, including each branch with itself; equality of the target indices plus inequality of source occurrences is the counterexample. All such arithmetic queries are over arbitrary integer $q\ge6$. A congruence $e\equiv f\pmod q$ is expressible as a finite disjunction $e-f=kq$ with constant integers $k$ because the indices lie between $0$ and $q-1$ and all coefficients are fixed. Thus ordinary quantifier-free linear integer arithmetic (QF\_LIA), with Boolean combinations, suffices. The position queries use the normal form in \eqref{eq:cell}. All checks are refutations of counterexamples, not checks of finitely sampled $q$. The SMT engine is Z3 \cite{z3}.

\section{Inductive separation of first-visit domains}
\label{sec:roots}
Root distinctness is the remaining hypothesis of Lemma~\ref{lem:chain}. In this certificate all root branch domains are boxes with bounds \eqref{eq:domain} possibly reduced by fixing an index to zero or shortening a last repetition interval by one. These equalities of domains are verified from the explicit branch coefficients.

\subsection{The first divergent address}
For a subtree instance $U$, write $S(U)$ for the root cells specified by occurrences descending from it, in its local frame. If the children are $U_j$ with preceding frame transformations $g_j$, then
\[
S(U)=\bigcup_j g_j S(U_j).
\]
An induction on the syntax tree proves root position injectivity if the translated root sets of distinct child instances are disjoint, and each child satisfies the induction hypothesis. Repetition nodes have one syntax child but many ordered child instances. We may therefore restrict any comparison of two distinct root addresses to their first differing concatenation child or first differing repetition index; their entire preceding frame is common and cancels. For a repetition with order-$q$ endpoint $u$, relative transformations of copies $m,n$ use only $u^{n-m}$.

The relative comparison is now parameterized by the remaining repetition variables in the two paths, with the first differing index replaced by a single difference $D=(n-m)\bmod q$. If the two index bounds are $q+u$ and $q+v$, a necessary domain condition for different copies is
\[
1\le D\le q-1,\qquad
D\le q+v-1\ \text{or}\ D\ge 1-u.
\]
Here a fixed-zero index contributes no positive difference in its direction. For two addresses of the same leaf type we may orient the pair with the first copy smaller and retain only the first inequality. Empty intervals contribute no address; allowing extra values from an overapproximation is harmless for a refutation. This yields a finite list of comparison cases with affine labels and a shift, as in \eqref{eq:cell}. Renaming independent variables or reflecting an interval by $x\mapsto q+B-1-x$ changes neither the possible comparisons nor their truth; deleting unused variables only enlarges the search. These normalizations and duplicate removal give the keys used below. The audit enumerates first-divergence cases independently of the generator and checks each normalized key.

\subsection{A finite search valid for every valence}
\label{sec:finite}
The following condition is checked for each normalized comparison, rather than assumed for general grammars. All affine coefficient vectors of the labels and the shift lie on one nested signed-prefix chain. In other words, after a permutation of index variables and choosing signs $\eta_j\in\{-1,1\}$, define
\[
\theta_0=0,\qquad \theta_j=\theta_{j-1}+\eta_j x_j\pmod q.
\]
Each label and the shift is $\theta_p+k$ for some fixed $p,k$. Each index bound is therefore a constraint on the representative of the oriented modular distance between successive phases. The difference constraint is of the same kind with an additional union of two intervals.

\begin{lemma}[Exhaustive cancellation search]\label{lem:search}
Let a finite reflection word have affine phase labels as above. To refute identity, recursively choose every possible pair of remaining letters, impose label equality, impose commutation with each surviving letter between them, and delete the pair. If every branch fails, the word is nonidentity throughout the parameter domain.
\end{lemma}
\begin{proof}
A nonempty identity word in a right-angled Coxeter group admits a pair of equal letters separated only by commuting letters, by the normal form theorem. Deletion of such a pair preserves the represented element. Each actual identity therefore follows at least one branch of the search to the empty word. Induction on the number of surviving letters proves the contrapositive. In \eqref{eq:cell} we apply the same test twice: once to $L$ and once to $L s_0s_1$, while imposing the zero-shift condition.
\end{proof}

A same-label constraint imposes a phase difference with an integer offset; commutation is the disjunction of differences $0,\pm1$ between the labels. Maintain phase equations by weighted connected components, with an integer potential for each connected vertex relative to its component. If a new equation connects two different components, merge them and shift potentials. If already connected, it requires a known integer difference to be divisible by $q$. For each connected consecutive phase pair, the exact index distance is now known modulo $q$, so its allowed intervals can be tested. An unconnected pair need not be tested: omitting its restriction only enlarges the set of possible assignments. At a commutation comparison between already-connected phases, use the union of the three divisibility conditions instead of splitting the search; their truth depends only on $q$. For phases in different components branch on all three alternatives. A bitset of permitted valences is intersected with each additional test.

\begin{lemma}[Stable tail]\label{lem:tail}
Let there be $n$ difference variables, and choose
\[
 C\ge\max\{2,\ |k|+2,\ 2-B_j,\ 2-u,\ 2-v\},
\]
where the maximum includes all existing endpoints and constants. The tests in the above search are constant in truth for all $q>2C(n+3)+4$. Thus one concrete representative above that threshold suffices in addition to all lower valences.
\end{lemma}
\begin{proof}
Every imposed equation has an offset of absolute value at most $2C$, since it comes from two label constants and a displacement of $0$ or $\pm1$ (the shift condition has just one constant). The spanning forest of merged components has at most $n$ edges on any simple path between phases. Integer potential differences are sums of offsets on such paths, so have magnitude at most $2Cn$. Divisibility checks on a connected pair add at most $2C$; for $q$ exceeding the displayed threshold a nonzero such value is never divisible by $q$. For an oriented known difference $d$ of magnitude at most $2Cn$, its representative is $d$ if nonnegative and $q+d$ otherwise. Comparing this with zero, $q+B_j$, or the extra endpoints $q+v-1$ and $1-u$ has a truth value independent of $q$ above the threshold: the constants are bounded by $C$, and the linear terms in $q$ either cancel or dominate them. All tested constraints are of these forms. Hence along any fixed recursion branch, the initial set and every intersection have identical behaviour throughout the large-valence tail. Branch choices, component merges and offsets themselves are independent of $q$. The assertion follows by induction on the search tree.
\end{proof}

The actual implementation allows a larger conservative cap if desired, represents the integers from $q_{\min}$ to $\mathrm{cap}+1$ in a bitset and treats the last value as the entire tail. The maximum cap in this proof is 1,516. A nonempty residual search possibility is not a counterexample by itself, due to the deliberate overapproximation. Only complete exhaustion is reported as \texttt{unsat}; a node limit is reported separately. Memoization canonicalizes component IDs and potentials, and stores the complete residual position mask and possible-valence bitset; it does not identify states by a hash alone.

\section{Verification and return proof}
\label{sec:verification}
The supplied checker generates the arithmetic obligations from the exact grammar and the predecessor data. Table~\ref{tab:certificate} records cumulative sizes. A leaf type is a syntactic bit occurrence, not an expanded time. Root comparisons include distinct instances of the same leaf. The 175,071 distinct relative keys each require two identity exclusions, giving 350,142 checked search parts. All these parts are refuted. Their first divergent address is unique, so the separation induction of Section~\ref{sec:roots} applies throughout the grammar.

\begin{table}[ht]
\centering
\caption{Cumulative certificate sizes. $P_7,P_8,P_9,P_{10}$ end immediately before the indicated return is read.}
\label{tab:certificate}
\begin{tabular}{lrrrr}
\toprule
Prefix & Leaf types & Rules & Root types & Comparison cases\\
\midrule
$I W_4 W_5 W_6$ & 192 & 396 & 37 & 877\\
$I W_4\cdots W_7$ & 402 & 856 & 75 & 3,470\\
$I W_4\cdots W_8$ & 822 & 1,798 & 151 & 13,729\\
$P_7$ & 1,696 & 3,730 & 308 & 56,050\\
$P_8$ & 1,697 & 3,734 & 308 & 56,050\\
$P_9$ & 3,516 & 7,718 & 634 & 218,542\\
$P_{10}$ & 3,517 & 7,724 & 634 & 218,542\\
\bottomrule
\end{tabular}
\end{table}

The local checker verifies 3,517 coverage obligations and 7,941 branch-pair disjointness obligations, temporal order, valid target indices, colour alternation, and exact cell equality (7,090 non-root branches). It checks 31,069 pairs for predecessor injectivity. All counterexample queries are unsatisfiable. Together with root separation, these are the hypotheses of Lemma~\ref{lem:chain}; thus $P_{10}$ is legal for all integers $q\ge6$.

The return property is a different verification. For each leaf type $i$, test whether its formal frame satisfies \eqref{eq:cell} relative to the origin, with explicit exceptions for the marker addresses in Table~\ref{tab:marker}. These exceptions are proved to be in range, have the stated symbolic times, and fix the initial square. Each exception has its own cell-identity query with the equality negated. For all other indices the origin equality is itself the counterexample. Depending on the representative, the SMT exclusion uses a necessary abelianization (parity) condition, the full deterministic reducer, or a cancellation-matching encoding. In the latter, a true identity admits a perfect pairing of equal letters with commuting labels on crossing pairs: each cancellation during reduction pairs equal letters, and crossing pairs must commute. Thus requiring such a matching is a necessary condition for equality to the identity; the same test after appending $s_0s_1$ covers the other cell-stabilizer element. Unsatisfiability of any such necessary condition suffices to exclude origin equality. The first 192 types are checked directly; the remaining 3,325 types give 3,319 representatives after normalizing the affine residue expressions, retaining distinguished marker types separately. Every origin exclusion is unsatisfiable. All 3,522 origin SMT scripts (including marker-pose and endpoint checks) were replayed; the later queries were also checked against regenerated predicates. The endpoint of $P_{10}$ is checked separately because it is not itself a read in the prefix.

\begin{table}[ht]
\centering
\caption{Formal markers, using zero-based leaf numbers and zero-based indices. Endpoint $P_{10}$ is not a leaf.}
\label{tab:marker}
\begin{tabular}{c r l l}
\toprule
Time & Leaf & Repetition indices & Meaning\\
\midrule
$0$ & 0 & $(0)$ & Initial read\\
$R_1$ & 2 & $(0,0)$ & First return\\
$R_2$ & 3 & $(0,0,q-1)$ & Second return\\
$R_3$ & 4 & $(0,2)$ & Third return\\
$R_4$ & 11 & $(0)$ & Fourth return\\
$R_5$ & 14 & $(0,2)$ & Fifth return\\
$R_6$ & 10 & $(1)$ & Sixth return\\
$R_7$ & 1696 & $(0)$ & End of $P_7$\\
$R_8$ & 1697 & $()$ & End of $P_8$\\
$R_9$ & 3516 & $(0)$ & End of $P_9$\\
$R_{10}$ & --- & --- & Endpoint of $P_{10}$\\
\bottomrule
\end{tabular}
\end{table}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
The grammar is explicitly given in Appendix~\ref{app:grammar}. The certificate and exhaustive search establish its all-white legality, as just proved. The marker time identities and origin exclusions establish that the only positive returns up to its terminal position are the ten listed markers, in strict chronological order. All successive differences are positive for $q\ge6$: substituting $q=u+6$ into the nine differences gives polynomials in $u$ with nonnegative coefficients and strictly positive constant terms. Recursive evaluation of $|P_i|$ yields \eqref{eq:r7}--\eqref{eq:r9}, and the extra block of $q$ ones gives the two $q$ gaps. The tenth endpoint is $c$, fixing the origin. Hence the claims hold on the actual trajectory.
\end{proof}

\section{Counting different squares}
As a consequence of the root criterion, the number of different squares read in a legal prefix is exactly the number of root occurrences, not the number of all visited occurrences. For each root type multiply its independent index-range lengths (a fixed index contributes one) and sum across types. Denote the number read at times $0\le t<R_j$ by $N_j$. The $q$-step gaps have no extra roots. Summation gives
\begin{align*}
N_7=N_8={}&q^9-16q^8+101q^7-309q^6+424q^5\\
&-66q^4-349q^3+129q^2+78q+8,\\
N_9=N_{10}={}&2q^9-32q^8+202q^7-620q^6+869q^5\\
&-204q^4-627q^3+306q^2+108q-3.
\end{align*}
In particular $N_j/R_j=1-3/q+4/q^2+O(q^{-3})$ for $j=7,8,9,10$, by expansion of the displayed polynomials. This is a fixed-prefix, large-$q$ result, not an assertion about the infinite-time visitation density. On the finite direct simulations, the numbers of different squares before $R_{10}$ are $397221,3563053,19999197,83556033$ at $q=6,7,8,9$. This provides a numerical check of the consequence without being used in the all-valence proof.

\section{Reproducibility and limitations}
The public reproducibility repository includes the exact grammar, affine predecessor data, normalized comparisons, C++17 exhaustive search, SMT query generators, origin SMT scripts, verification logs and a README with commands. The arithmetic and search are distinct: a replay can regenerate the predecessor queries from the certificate without any training traces, and regenerate the relative keys from the hierarchy. The root-search recursion is complete for refuting identities as established above, and the cutoff is not a fixed finite-valence conjecture. The checker reports explicit unknown/limit statuses rather than silently counting them as successes. No floating-point geometric comparisons are used in the proof. Direct replay at selected valences is an additional check only.

The proof is computer-assisted; it relies on the stated group presentation, the mathematical reductions in the paper, the implementations and the integer arithmetic solver. The data and programs are supplied to permit independent reproduction. Assertions in the Python verification scripts must remain enabled (do not run Python with the \texttt{-O} flag). It is not a formally kernel-checked proof and has not yet been independently replicated by an external referee. The claim covers every integer $q\ge6$ and exactly the stated prefix. We make no claim for $q=5$, about the eleventh return, about arbitrary hierarchy depth, or about the formation of a highway. Establishing a uniform geometric separation invariant valid at every depth would strengthen this fixed-depth proof.

\paragraph{Data and code availability.} The complete verification materials are available at \url{https://github.com/daesaka/langton-tenth-return-verification}. The two supplementary archives must be extracted into the same directory; a SHA-256 manifest and a README provide integrity checks and instructions for regenerating or checking all obligations. No proprietary dataset is required.

\paragraph{AI assistance.} Generative AI (ChatGPT) was used extensively in exploring candidate words, devising and implementing the verification, and preparing the text. Acceptance of the mathematical claims depends on the explicit witnesses, arguments and reproducible computation, rather than on generated text. The computational artifacts record the exact verification rather than relying on AI-generated assertions.

\appendix
\section{Explicit binary grammar}\label{app:grammar}
Juxtaposition is concatenation and $U^m$ is $m$ repetitions (including zero repetitions). In this appendix $0,1$ stand for one-letter words. The following definitions, in order, determine the full prefix, and so no extrapolation or unspecified hierarchy rule is needed:
\begin{align*}
Y&=1^q,\quad X=0^q,\quad M=1X,\quad H=0M^{q-2}Y,\quad L=0M^{q-4},\\
I&=0^{q-1}H^{q-1}L\word{11},\\
W_3&=\word{00}M^{q-3}YH^{q-2}L\word{110},\\
W_4&=W_3^{q-2}0,\\
J_0&=L\word{11011}0M^{q-3}Y,\\
K&=Y\,0\,1^{q-4}H^{q-2}J_0 H^{q-2}L\word{110},\\
A&=Y\,0\,1^{q-4}H^{q-2}0M^{q-5}\word{11},\\
U&=W_4^{q-2}A W_3^{q-4}0,\\
W_5&=W_4^{q-2}K W_3^{q-5}0,\\
W_6&=W_5^{q-5}U,\qquad G=W_5^{q-6}U,\\
W_7&=W_6^{q-3}G,\qquad W_8=W_7^{q-2}W_6^{q-5}G,\\
D&=Y\,0\,1^{q-5}H^{q-2}L\word{110},\\
J&=0M^{q-3}YH^{q-2}L\word{110},\\
F&=W_7^{q-3}W_6^{q-3}W_5^{q-5}W_4^{q-2}A,\\
B&=F W_3^{q-5}0 W_4^{q-2}D\word{10},\\
Z&=J W_3^{q-5}0 W_4^{q-2}D\word{111}J W_3^{q-6}0,\\
T&=Z W_6^{q-5}G,\\
N&=F W_3^{q-6}0W_6^{q-4}G,\\
V&=\word{100}(Y0)^{q-3}\word{010011}T,\\
E&=W_8^{q-5}B Y0^{q-4},\qquad Q=0^3 V N,\\
W_9&=E Y0 Q,\qquad \widetilde W_9=E0Y Q,\\
P&=I W_4 W_5 W_6 W_7 W_8,\\
P_7&=P E0,\qquad P_8=P_7Y,\\
P_9&=P\widetilde W_9 E,\qquad P_{10}=P_9Y.
\end{align*}
The names $H,L$ here denote words and are unrelated to the group $H$ or a reflection label list $L$ used earlier. For exact machine correspondence, these definitions are \texttt{J2/bridge\_grammar.py}; the occurrence numbering follows its explicit syntax tree (including its nesting of concatenation nodes); constant powers are unfolded, while variable repetitions retain a single child. The four prefix lengths are evaluated recursively. In particular the length of $P_9$ is $|P_7|+|W_9|-1$.

\end{document}